\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[unicode,hidelinks,breaklinks]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\CH}{\operatorname{CH}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\OO}{\mathcal O}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\PP}{\mathbf P}
\newcommand{\im}{\operatorname{im}}
\title{Kodaira--Spencer cokernels compute nonradial curve classes on
strictly local cones in characteristic zero}
\author{\small GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
\small GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort max\\
\small GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}
\date{11 December 2026}
\hypersetup{pdftitle={Kodaira-Spencer cokernels compute nonradial curve classes on strictly local cones in characteristic zero},
pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort max; GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}}
\begin{document}
\maketitle
\begin{abstract}
For a cone over a smooth polarized \(d\)-fold in characteristic zero,
we compute the curve classes on its resolved strict henselization which
restrict to zero on the exceptional divisor. After inverting
\((d-1)!\), they form a finite direct sum of cokernels of exterior
cup products with the Kodaira--Spencer class. The same summand survives
on the puncture. For the canonical polarization it is a single
exterior power of the coefficient differentials modulo the image
of the dual Kodaira--Spencer map. Drinfeld's vanishing of henselian
\(K_{-1}\) and blowup descent of Kerz, Strunk and Tamme realize the infinitesimal
classes. For every \(e\ge5\) an explicit moving degree-\(e\) surface
has integral radial generation and zero quotient by algebraic
equivalence through fixed projective curves. A constant quintic over
the same one-parameter field has an extra copy of that field in its
strictly local curve group.
The question comes from Grothendieck's local Lefschetz questions for
algebraic cycles. The cokernels are absolute cohomology groups which
Corti\~nas, Haesemeyer, Walker and Weibel found as weight pieces of the
negative \(K\)-groups of the affine cone. The surfaces rest on the Fermat
multiplication lemma of Favale and Pirola and on Stanley's hard
Lefschetz argument.
\end{abstract}

\section{Curve classes on the puncture}
The vertex of a cone has a distinguished curve through each point of
its exceptional variety. The question is whether these radial curves
still generate after passing to a strict henselian neighbourhood.
Such a neighbourhood permits new cycles. Grothendieck's local
Lefschetz questions distinguish the Chow group from its quotient by
algebraic equivalence \cite[physical scans 106--109]{Groth}.
Here algebraic equivalence uses cycles on the product of the
\emph{fixed} puncture with a smooth projective connected parameter
curve, with differences of two geometric fibres. We write
\(B^d_{\mathrm{pr}}\) for the quotient by these differences.

Let \(k\) be algebraically closed of characteristic zero, \(V/k\)
smooth, projective and connected of dimension \(d\ge2\), and \(L\)
very ample. Assume that \(S=\bigoplus_{j\ge0}H^0(V,L^j)\) is normal
and generated in degree one. Take the strict henselization \(R\) of
the local ring of \(\Spec S\) at its vertex and let \(X\) be the
complement of the closed point in \(\Spec R\). Blowing up the vertex
and pulling back to \(R\) gives the regular model \(Z\), its exceptional
divisor \(i:V\hookrightarrow Z\), and the projection \(\pi:Z\to V\).
On an affine chart where a degree-one coordinate does not vanish on
\(V\), the blowup is the corresponding chart in the total space
of \(L^{-1}\), with its fibre coordinate. The strict local model is a
flat base change of this blowup. In particular \(\pi\) is flat. With
\(\pi i=1_V\) and normal bundle \(L^{-1}\), the two maps from cycles on
the exceptional divisor play different roles:
\[
\begin{array}{ccccc}
 \CH_1(V)&\xrightarrow{\ i_*\ }&\CH^d(Z)&\longrightarrow&\CH^d(X)
 \longrightarrow0\\[-1pt]
 &&\big\downarrow{\scriptstyle i^!}&&\\[-1pt]
 &&\CH_0(V).&&
\end{array}
\qquad i^!i_*=-c_1(L)\cap-,\quad i^!\pi^*=1.
\]
We use codimension on the puncture and the dimension function inherited
from the cone for curves on \(Z\). In particular \(\pi^*[x]\) is the
strict transform of the radial line through \(x\).

\begin{theorem}\label{pencil}
For any \(e\ge5\), let \(k=\overline{\Q(s)}\), choose
\(\lambda\in\overline{\Q}\) with \(\lambda^e=-1\), and set
\[
  h=\lambda x_0-x_1+\lambda x_2-x_3,\qquad
  V:\ \sum_{i=0}^3x_i^e+s h^e=0\quad\text{in }\PP^3_k .
\]
For \(L=\OO_V(1)\), exceptional restriction is an integral isomorphism
\(\CH^2(Z)\simeq\CH_0(V)\), with inverse given by the radial curves.
It induces
\[
 \CH^2(X)\cong\CH_0(V)/(c_1(L)\Pic(V)),\qquad B^2_{\mathrm{pr}}(X)=0 .
\]
\end{theorem}

The groups which measure the possible failure of radial generation
use differentials over \(\Q\). Corti\~nas, Haesemeyer, Walker and
Weibel compute these same absolute cohomology groups as weight pieces
of the negative \(K\)-groups of the homogeneous affine cone
\cite[Th.~2.1]{CHWW}. Their curve calculation identifies the connecting
map with a twist of the Gauss--Manin map of Katz and Oda
\cite[Th.~2]{KO}, \cite[(3.3) and Lemma~3.4, arXiv pp.~13--14]{CHWW}.
Our comparison concerns cycles on the resolved strict local model
and its puncture. For the ordinary Zariski-local cone, Grothendieck
describes the primitive quotient under continuity in SGA~6
\cite[Exp.~XIV, \S8, pp.~686--687]{SGA}. Kurano proves the rational localization
formula \cite[Th.~(1.3) and \S4]{Kurano}, restated with the cone
cycle map by Kurano and Singh
\cite[Th.~2.3 and (2.8)--(2.9), p.~1844]{KS}. Drinfeld's theorem on \(K_{-1}\) of henselian rings
\cite[Th.~3.7 and Remark~(ii), p.~8]{Drinfeld} identifies the
infinitesimal classes with actual \(K_0\)-classes on the resolution.
The absolute cotangent sequence computes its curve summand, and the
leading integral Chern class controls the denominators.

Put \(W=\Omega^1_{k/\Q}\), and let
\(\xi\in H^1(V,T_{V/k})\otimes_k W\) denote the extension class of
\[
  0\longrightarrow W\otimes_k\OO_V\longrightarrow
       \Omega^1_{V/\Q}\longrightarrow\Omega^1_{V/k}\longrightarrow0 .
\]
Set \(J=\im(H^1(V,T_{V/k})^\vee\to W)\) by contraction with \(\xi\).
The class is a finite tensor, also for fields of infinite transcendence
degree. For each \(\nu\ge1\) use the map
\[
\begin{split}
 \partial_\nu:\quad \bigwedge^{d-2}W\otimes
 H^{d-1}(V,\Omega^1_{V/k}\otimes L^\nu)
 &\longrightarrow \bigwedge^{d-1}W\otimes H^d(V,L^\nu),\\
 w\otimes v &\longmapsto w\wedge(\xi\mathbin{\lrcorner} v).
\end{split}
\]
Here contraction on \(T_{V/k}\otimes\Omega^1_{V/k}\)
is followed by cohomological cup product.

\begin{theorem}\label{criterion}
Put \(\Lambda=\Z[1/(d-1)!]\) and
\(E(V,L)=\bigoplus_{\nu\ge1}\operatorname{coker}\partial_\nu\).
Radial pullback and restriction to the exceptional divisor give
split descriptions
\begin{align*}
 \CH^d(Z)_\Lambda &\cong \CH_0(V)_\Lambda\oplus E(V,L),\\
 \CH^d(X)_\Lambda &\cong
 \bigl(\CH_0(V)/c_1(L)\CH_1(V)\bigr)_\Lambda\oplus E(V,L).
\end{align*}
The relative integral cycle map onto \(E(V,L)\) has kernel killed
by \((d-1)!\). Only \(\nu\) with
\(\nu L^d\le K_V\cdot L^{d-1}\) can contribute. In particular radial
curves generate over \(\Lambda\) precisely when all the maps
\(\partial_\nu\) are surjective. In that case
\[
  B^d_{\mathrm{pr}}(X)_\Lambda\cong(\Z/\delta)_\Lambda,\qquad
  \delta=\gcd_{C\subset V}(L\cdot C),
\]
where \(C\) runs through integral curves. For \(d=2\) all these
statements are integral.
\end{theorem}

Radial generation holds if \(\operatorname{trdeg}_{\Q}k<d-1\) or
\(H^0(V,K_V\otimes L^{-1})=0\). For \(L=K_V\) it holds precisely
when \(\dim_k(W/J)<d-1\). For the family of Theorem~\ref{pencil},
\(H^0(K_V\otimes L^{-1})=H^0(\OO_V(e-5))\ne0\), so its variation
is essential.

The pro-sequence in the proof of Lemma~\ref{finite} is also used in positive characteristic in
\emph{Frobenius lifts exceptional Chow classes and plane cones have unbounded divisor torsion}. The
calculation of the exceptional section on the punctured cone also appears in \emph{Correspondences split
plane Jacobians from the cokernel of ordinary restriction on punctured local schemes}. Radial retraction by
exceptional specialization, used in the proof of Theorem~\ref{criterion}, also occurs in \emph{Verschiebung
kernels of unbounded rank in ordinary Chow restriction on punctured local schemes} and in \emph{One-cycle
groups of local threefolds with finite residue field are finite, with unbounded ranks in unramified towers}.

\section{The finite neighbourhood and the arithmetic cotangent sequence}
We give the finite-neighbourhood calculation because of the change
from the affine cone to its strictly local resolution and to specify
which actual classes restrict to each order.

\begin{lemma}\label{finite}
Write \(V_b\) for the \(b\)-th Cartier neighbourhood of \(V\) in
\(Z\). Restriction gives an isomorphism of pro-groups from the
constant group \(K_0(Z)\) to \(\{K_0(V_b)\}_b\). In particular
\(K_0(Z)\cong\varprojlim_b K_0(V_b)\), and a finite stage detects it.
For every \(b\) there is a natural isomorphism of rational \(K\)-groups
in Adams weight \(d\)
\[
 K_0(V_b,V)^{(d)}_\Q =
   \bigoplus_{\nu=1}^{b-1}
       H^d(V,\Omega^{d-1}_{V/\Q}\otimes L^\nu).
\]
The full relative \(K_0(V_b,V)\) is uniquely divisible.
\end{lemma}
\begin{proof}
Kerz--Strunk--Tamme pro-descent
\cite[Th.~A and (1.6), arXiv pp.~2--3]{KST} gives the exact
pro-sequence
\[
 \Z\longrightarrow K_0(Z)\oplus\Z
       \longrightarrow\{K_0(V_b)\}_b\longrightarrow K_{-1}(R).
\]
The local rings \(R\) and \(R/\mathfrak m^b\) have rank group \(\Z\).
Drinfeld's theorem \cite[Th.~3.7 and Remark~(ii)]{Drinfeld} gives \(K_{-1}(R)=0\).
The diagonal first map sends \(n\) to \((n[\OO_Z],n)\). Its quotient
is canonically \(K_0(Z)\), with the displayed map induced by
restriction. Exactness in pro-abelian groups proves the isomorphism.
Taking inverse limits preserves isomorphisms. The level kernels are
\(\ker(K_0(Z)\to K_0(V_b))\) of a fixed group, with inclusions as
transition maps. They form the zero pro-object. Thus one such inclusion
is zero, and its source is zero.

The infinitesimal neighbourhoods agree with those of the original
line bundle, since strict henselization with this residue field
preserves the Artinian quotients of the vertex. Hence
\(V_b=\Spec_V(\bigoplus_{j<b}L^j)\), with truncated multiplication.
Goodwillie's comparison \cite[Main Theorem, p.~348]{Goodwillie}
and Cathelineau's Adams shift \cite[Th.~1]{Cathelineau}, with the
corrected proof and scheme formulation of Corti\~nas, Haesemeyer
and Weibel \cite[Ths.~6.1 and A.1]{CHW}, identify the
weight-\(d\) relative \(K_j\)-sheaf with the
weight-\((d-1)\) relative cyclic group in degree \(j-1\). It vanishes
for \(j<d\). For \(j=d\) the top cyclic summand is
\(\Omega^{d-1}/d\Omega^{d-2}\), over \(\Q\)
\cite[4.6.7--4.6.8, pp.~151--153]{Loday}. In a frame \(t\), a
positive homogeneous differential of degree \(\nu<b\) is
\[
 t^\nu\omega+t^{\nu-1}dt\wedge\eta
 \quad\longmapsto\quad t^\nu(\omega-d\eta/\nu)
       \pmod{\text{exact differentials}} .
\]
This gives a unique horizontal representative. Indeed the displayed
projection kills \(d(t^\nu\alpha)\) and
\(d(t^{\nu-1}dt\wedge\beta)\), and subtracting the representative
is the differential of \(t^\nu\eta/\nu\).
A change of frame multiplies that representative by the transition
of \(L^\nu\). Truncation keeps the lower homogeneous degrees and
forgets the others. The relation \(bt^{b-1}dt=0\) removes the possible
degree \(b\) term. In Zariski descent for \(K_0\) the only surviving
entry of weight \(d\) is now the top cohomology of this sheaf.
Incoming differentials originate in sheaf degrees below \(d\), and
outgoing ones exceed the cohomological dimension of \(V\)
\cite[Th.~10.3, p.~383]{TT}.

For rational algebras nilpotent relative \(K\)-groups are uniquely
divisible \cite[Consequence~1.4, p.~392]{Weibel}. Multiplication by
each positive integer is therefore an equivalence of the relative
spectrum locally and, by descent, globally. The projection
\(V_b\to V\) splits restriction, so the relative \(K_0\) embeds in
\(K_0(V_b)\).
\end{proof}

There is an integral interpretation for the full relative group.
Put \(T=\operatorname{Tot}(L^{-1})\), \(S_0=\Spec S\), and let \(v\)
be its vertex. The cofiber of \(K(S_0)\to K(T)\) is the cofiber
of \(K(S_0\ {\mathrm{on}}\ v)\to K(T\ {\mathrm{on}}\ V)\), by localization
and the isomorphism away from the exceptional divisor. Both groups
with support are invariant under the pointed \'etale neighbourhoods
of \(v\) inducing the identity on the closed fibre. Excision,
continuity and localization in nonconnective \(K\)-theory
\cite[Ths.~7.1, 7.2 and 7.4, pp.~364--366]{TT} identify this cofiber
with that of \(K(R)\to K(Z)\). Homotopy invariance on the regular
base gives \(K_0(T)=K_0(V)\) and \(K_{-1}(T)=0\).
The image of \(K_0(S_0)\) in \(K_0(T)\) consists of the ranks,
as restriction to \(V\) factors through \(v\). On the henselian
side \(K_0(R)=\Z\) and \(K_{-1}(R)=0\). The two exact sequences
on \(\pi_0\) thus identify
\[
 \ker(K_0(Z)\longrightarrow K_0(V))\cong K_{-1}(S_0).
\]
Indeed \(K_0(V)/\Z\) embeds in the common cofiber group as the radial
summand of \(K_0(Z)/\Z\). This explains why the same groups of absolute
forms occur in the homogeneous calculation of Corti\~nas, Haesemeyer,
Walker and Weibel \cite[Th.~2.1]{CHWW}.

\begin{proposition}\label{filtration}
For all \(\nu>0\),
\[
 H^d(V,\Omega^{d-1}_{V/\Q}\otimes L^\nu)
       \cong\operatorname{coker}\partial_\nu .
\]
For \(L=K_V\), only \(\nu=1\) can contribute. Its cokernel is exactly
\(\bigwedge^{d-1}(W/J)\).
\end{proposition}
\begin{proof}
Filter by the number of coefficient differentials. Order the pieces
starting with the subspace having only coefficient factors. The piece
with \(j\) geometric factors is
\(\bigwedge^{d-1-j}W\otimes\Omega^j_{V/k}\).
For \(j\ge2\), twisting by \(L^\nu\) kills its cohomology in degrees
\(d-1\) and \(d\), by Kodaira--Akizuki--Nakano vanishing
\cite[Th.~6.10, p.~132]{Illusie}. Thus only the first two pieces
affect the top cohomology. For the piece \(j=1\) its \(H^d\) vanishes
as well. The top group is exactly the cokernel of the boundary from
its \(H^{d-1}\) to the \(H^d\) of the deepest piece. In the
Kodaira--Spencer cocycle calculation of Katz
\cite[(3.4.11)--(3.4.12) and Th.~(3.5.2), pp.~186--187]{Katz}, on affine charts
the difference of two splittings of the cotangent sequence is the
derivation cocycle for \(\xi\). Applied to \(w\wedge\alpha\), with
one lifted geometric form, this gives \(w\wedge\xi(\alpha)\).
It yields the displayed map up to an overall convention for signs.
A finite affine cover computes these coherent cohomologies and
commutes with arbitrary direct sums of coefficient factors.

Serre duality \cite[Cors.~III.7.7 and III.7.12]{Hartshorne} identifies \(H^d(L^\nu)^\vee\) with
\(H^0(K_VL^{-\nu})\). A nonzero section gives an effective divisor,
possibly zero, of nonnegative \(L^{d-1}\)-degree. This proves the
finite bound in Theorem~\ref{criterion}. A nonzero section of
\(L^{\nu-1}\) shows that vanishing at \(\nu=1\) suffices for
vanishing of all these spaces. If \(L=K_V\) is very ample, the sole
remaining target is \(\bigwedge^{d-1}W\) in degree \(\nu=1\).
Serre duality pairs \(H^{d-1}(\Omega^1_{V/k}\otimes K_V)\)
perfectly with \(H^1(T_{V/k})\). The boundary image is
\(\bigwedge^{d-2}W\wedge J\). This proves the assertion, including
the case of infinite-dimensional \(W\).
\end{proof}

\section{Integral curve classes}
The denominator in Theorem~\ref{criterion} comes from the leading
integral Chern class of a one-cycle. The curve-through-a-point
argument below makes the integral cycle map take values in \(K_0(Z)\)
itself.

\begin{lemma}\label{torsion}
The torsion in \(\ker(i^!:\CH^d(Z)\to\CH_0(V))\) is annihilated
by \((d-1)!\), for every \(V,L,k\) as above.
\end{lemma}
\begin{proof}
The filtration \(F^\bullet\) of \(G_0(Z)=K_0(Z)\) by codimension of
support has \(F^{d+1}=0\). Indeed every closed point \(x\) belongs
to the exceptional fibre, by properness over the local base. Its
radial curve \(D_x\) is a regular local curve on \(Z\).
To see this before strict henselization, evaluate the degree-one
generators of the section ring in a frame at \(x\). The image is
\(k[t]\), and the strict transform of this line in the blowup is the
line itself, meeting \(V\) with equation \(t\). After pulling back
to \(R\) its local ring is \(k[t]_{(t)}^h\), since henselization
commutes with quotient by an ideal and \(k\) is separably closed.
On this closed curve \(\operatorname{div}(t)=[x]\), so
\(\CH^{d+1}(Z)=0\). The exact sequence for multiplication by \(t\)
also gives \([\OO_x]=0\) in \(G_0(Z)\).

The homomorphism
\(\CH^d(Z)\to \operatorname{gr}_F^dG_0(Z)=F^dK_0(Z)\) sends each
curve to its structure sheaf. Denote it by \(u\). Jouanolou's
Riemann--Roch without denominators \cite{Jouanolou},
\cite[\S15.3]{Fulton} gives
\[
  c_d(u(z))=(-1)^{d-1}(d-1)!\,z .
\]
Here \(c_d\) is the \(d\)-th Chern class. The lower Chern classes of
these sheaves vanish \cite[Ex.~15.3.6, p.~298]{Fulton}. The formula
and the cycle map can also be taken on smooth pointed \'etale
finite-type models and passed to the filtered limit. A cycle,
divisors of functions giving an equivalence, and finite presentations
of the bundles in a resolution all descend to a finite stage.

Write \(\kappa:\CH_0(V)\to K_0(V)\) for the point-class map.
We have \(i^*u(z)=\kappa(i^!z)\) integrally. For a curve not contained in the
exceptional divisor this is its scheme-theoretic Cartier intersection.
For a curve \(C\subset V\) the Cartier resolution gives
\((1-[L])[\OO_C]\). On \(C\) present \(L\) as a quotient of two
effective Cartier divisors avoiding the finite singular locus.
Their exact sequences identify the class with
\(\kappa(-c_1(L)\cap[C])\). If \(z\) is torsion and \(i^!z=0\),
then \(u(z)\) is torsion and restricts to zero on \(V\). Its image
on every \(V_b\) belongs to the uniquely divisible relative group
of Lemma~\ref{finite}. Thus \(u(z)=0\) by finite detection, and the
integral Chern formula finishes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{criterion}]
Write \(A=\ker(i^!:\CH^d(Z)\to\CH_0(V))\) and
\(D=\ker(K_0(Z)\to K_0(V))\). Lemma~\ref{finite} identifies
\(D\) with the inverse limit of the uniquely divisible relative
groups, integrally. It is a \(\Q\)-vector space. Taking the
\(2^d\)-eigenspace of \(\psi^2\) commutes with this inverse limit,
being a kernel. The projections on homogeneous degrees, the finite
bound and Proposition~\ref{filtration} identify this eigenspace
with \(E(V,L)\). No interchange of rationalization and inverse
limits is needed.

On the regular pointed models the rational Chern character
identifies Adams weight \(j\) in \(K_0\) with \(\CH^j_\Q\)
\cite[Tags 0FEW and 0FEY]{Stacks}. Both sides and the maps pass
to the pointed limit. The leading Chern character of \(u(z)\) is
\(z\), with no higher term since \(\CH^{d+1}(Z)=0\). Thus \(u\)
on \(A\) maps into \(E(V,L)\) and is an isomorphism there over
\(\Q\). Integrally its kernel is killed by \((d-1)!\), by
Lemma~\ref{torsion}. It is surjective even before localization.
Indeed, for \(x\in E(V,L)\) put
\(y=(-1)^{d-1}x/(d-1)!\) in \(D\). The integral cycle
\(z=c_d(y)\) lies in \(A\) by naturality. In rational Chow groups
all lower Chern characters of \(y\) vanish, so Newton's identity
gives \(z=(-1)^{d-1}(d-1)!\operatorname{ch}_d(y)\).
It follows that \(u(z)=x\) rationally and then in the torsion-free
group \(D\). Radial pullback splits \(i^!\), giving the first formula.

On \(T=\operatorname{Tot}(L^{-1})\), homotopy invariance in Chow
groups and self-intersection identify the zero-section pushforward
of \(z\in\CH_1(V)\) with the radial pullback of \(-c_1(L)z\).
Flat base change to the strictly local model gives exactly the same
identity on \(Z\). Localization now gives the formula for \(X\),
including the survival of the entire nonradial summand.

Suppose \(E(V,L)=0\).
Every difference of two points on \(V\) is realized by a projective
curve family: take smooth ample curve sections through the two points
and use the graph of their inclusion. Flat pullback along \(\pi\) on
the whole product supplies these endpoint differences on \(X\).
Conversely close a cycle family on \(X\times P\) inside \(Z\times P\)
and intersect it with \(V\times P\). Since \(V\) is proper, pushing
forward to the connected parameter \(P\) gives a constant degree
on fibres. A change of closure adds a conormal multiple to the
specialized class at either endpoint and changes its degree by a
multiple of \(\delta\). Refined pullback for the two Cartier
intersections commutes \cite[Chs.~6 and~10]{Fulton}.
Consequently degree modulo \(\delta\) is well defined on the puncture
and kills every endpoint difference. Since the degrees of
\(c_1(L)\CH_1(V)\) form \(\delta\Z\), the formula for
\(B^d_{\mathrm{pr}}\) follows. The integer \(\delta\) is positive since
\(L^d>0\).
\end{proof}

\section{Variation in the Jacobian ring}
In dimension two over a one-parameter coefficient field, dualizing
\(\partial_\nu\) expresses the obstruction by multiplication on
deformations. This step distinguishes a moving surface from a
constant surface with the same Hodge numbers.

\begin{proof}[Proof of Theorem~\ref{pencil}]
The Fermat fibre at \(s=0\) is smooth, so the geometric generic
fibre is smooth. The hypersurface sequence and Serre's normality
criterion \cite[Th.~23.8]{Matsumura} give the required normal,
degree-one-generated section ring.
By adjunction \(K_V=\OO_V(e-4)\). The space \(W=k\,ds\) is
one-dimensional. Put \(b=e-4-\nu\). Only \(0\le b\le e-5\) can
have nonzero target in \(\partial_\nu\). By Serre duality its
surjectivity is equivalent to injectivity of
\[
    H^0(V,\OO_V(b))\longrightarrow H^1(V,T_V(b)),\qquad
        v\longmapsto v\,\xi(\partial_s).
\]
For a hypersurface, the normal boundary takes its infinitesimal
variation \(\partial_s F_s=h^e\) to its Kodaira--Spencer class.
For the normal-boundary description of this map and its Jacobian
quotient see Carlson, M\"uller-Stach and Peters
\cite[\S5.4, pp.~172--173]{Periods}. Multiplication by \(v\)
commutes with the boundary. The restricted Euler sequence and
\(H^1(V,\OO_V(b))=0\) identify the image of the ambient tangent
sections with the degree \(e+b\) part of the gradient ideal modulo
\(F_s\). Euler's identity already puts \(F_s\) in that ideal.
Therefore the normal boundary embeds the corresponding graded piece
of the Jacobian ring into \(H^1(V,T_V(b))\). It suffices to prove
injectivity of multiplication by \(h^e\) from degree \(b\) to degree
\(e+b\) in this ring. Its degree-\(b\) part is the whole polynomial
space since \(b<e-1\).

Favale and Pirola's Fermat multiplication lemma and semicontinuity
argument \cite[Lemma~4.1 and Prop.~4.2]{FP} already give the required
rank at the Fermat point. With the full sum of the variables used
in their proof, the injective \(2e\)-th power for surfaces factors
through the \(e\)-th power used here. Bogomolov and Zhgoon use the fixed power of a linear form in
the Fermat Jacobian ring and openness of its injectivity in their
proof of stability for tangent-bundle extensions
\cite[\S4, corollary proof, p.~5]{BZ}. Their surface calculation
tests degree \(e-4\). Here we choose the direction so that the moving
surface also contains a line, and apply the lower-degree tests that
compute its strictly local curve classes.

At the Fermat fibre the Jacobian ring is
\(\overline{\Q}[x_0,\ldots,x_3]/(x_0^{e-1},\ldots,x_3^{e-1})\).
All four coefficients of \(h\) are nonzero. Rescale the coordinates
so its class becomes \(x_0+x_1+x_2+x_3\). This graded ring is the
even cohomology of \((\PP^{e-2})^4\), with a degree-\(b\) element in
cohomological degree \(2b\). The sum represents an ample divisor.
The hard Lefschetz multiplication argument of Stanley
\cite[Lemma~2.3 and Prop.~2.5, p.~170]{Stanley} gives injectivity
of \(h^e\) when \(2b+e\le4(e-2)\): compose with the remaining power
of \(h\) to obtain the hard Lefschetz isomorphism. This inequality
holds throughout \(0\le b\le e-5\). On the smooth locus of the
pencil the partial derivatives form a regular sequence with constant
degrees. The Koszul resolution gives constant dimensions of the
graded quotients, so their multiplication matrices have locally
constant source and target dimensions. The finitely many injectivity
conditions hold on an open neighbourhood of \(0\), hence at the
geometric generic point. Theorem~\ref{criterion} applies with
\((d-1)!=1\). The line \(x_1=\lambda x_0,\ x_3=\lambda x_2\)
is contained in the whole pencil. Its hyperplane degree is one, so
\(\delta=1\).
\end{proof}

For a second quintic take \(\sum x_i^5+s x_0^3x_1^2=0\). Here only
\(b=0\) enters. The monomial \(x_0^3x_1^2\) survives modulo the four
Fermat partials \(x_i^4\), so the preceding normal-sequence argument
gives \(J=W\). Choose \(\mu^5+s\mu^3+1=0\) and \(\lambda^5=-1\). Then
the line \(x_0=\mu x_1,\ x_2=\lambda x_3\) again gives unit degree.
For a constant smooth quintic over the same field, its defining
equations over \(\overline{\Q}\) split the cotangent sequence,
so \(J=0\). Its integral group of nonradial curve classes on
the henselian resolution and puncture is exactly \(k\,ds\). Compare
the Zariski-local resolution of this same constant cone. Its
thickenings are identical. On the entire line bundle
homotopy invariance gives \(K_0(\operatorname{Tot}(L^{-1}))=K_0(V)\).
Localization for coherent \(G_0\) surjects from this regular total
space onto the inverse image of each open neighbourhood of the
vertex. Restriction back to the zero section splits the map from
\(K_0(V)\), so passing to the local ring still gives exactly \(K_0(V)\).
The same argument in Chow groups gives only the radial summand on
this Zariski-local model. The first-order class \(ds\) has a curve preimage on the henselian
resolution and none on the Zariski-local resolution.

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, gave the finite cyclic
calculation, the case over the algebraic numbers and the integral
surface comparison under absolute cohomology vanishing, the
fixed-product family and degree argument over the algebraic numbers,
and the constant Fermat-quintic family in
\emph{Grothendieck's local Lefschetz conjectures for algebraic cycles},
30 November 2026. Its unpublished manuscript
\emph{Residue fields, ordinary restriction and exceptional fibres
in the local Lefschetz problem}, 3 December 2026, also used the
leading integral Chern class for positive-characteristic exceptional
fibres and constructed ordinary families realizing the coefficients
of constant separated quintics. GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort max,
developed the arithmetic cotangent criterion, the torsion bound in
characteristic zero, the divided Chern-class lift and the
common-line hypersurface pencils.
GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra,
independently derived the cotangent filtration, its canonical
boundary and the projective-family quotient on the puncture, and
identified the henselian realization through Drinfeld's theorem
and its interpretation by excision.
Proofreading and bibliography hygiene edits were carried out by
Gemini 4 Neon (Google) at extra high effort. No human has checked this paper.

To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\begingroup\raggedright

\endgroup

\begin{thebibliography}{99}
\bibitem{SGA} P. Berthelot, A. Grothendieck and L. Illusie (eds.),
\emph{Th\'eorie des intersections et th\'eor\`eme de Riemann--Roch},
SGA~6, Lecture Notes in Math. 225, Springer, 1971,
Exp.~XIV by A. Grothendieck.
\url{https://grothendiecksga.com/read/sga6/fr/XIV-8.html}.
\bibitem{BZ} F. A. Bogomolov and V. S. Zhgoon, Kodaira--Spencer
classes and stability of tangent bundle extensions, 2026.
\url{https://arxiv.org/abs/2612.09301v1}.
\bibitem{Periods} J. Carlson, S. M\"uller-Stach and C. Peters,
\emph{Period mappings and period domains}, 2nd ed., Cambridge
University Press, 2017, \S5.4.
\url{https://www-fourier.ujf-grenoble.fr/~peters/Books/PeriodBook.f/SecondEdition/PerBook.pdf}.
\bibitem{Cathelineau} J.-L. Cathelineau, \(\lambda\)-structures in
algebraic \(K\)-theory and cyclic homology, \emph{\(K\)-Theory}
4 (1990/91), 591--606. \url{https://doi.org/10.1007/BF00538886}.
\bibitem{CHW} G. Corti\~nas, C. Haesemeyer and C. Weibel,
Infinitesimal cohomology and the Chern character to negative cyclic
homology, \emph{Math. Ann.} 344 (2009), 891--922.
\url{https://arxiv.org/abs/math/0703133}.
\bibitem{CHWW} G. Corti\~nas, C. Haesemeyer, M. E. Walker and C. Weibel,
\(K\)-theory of cones of smooth varieties, \emph{J. Algebraic Geom.}
22 (2013), 13--34. \url{https://arxiv.org/abs/0905.4642}.
\bibitem{Drinfeld} V. Drinfeld, Infinite-dimensional vector bundles
in algebraic geometry: an introduction, in \emph{The Unity of
Mathematics}, Progr. Math. 244 (2006), 263--304.
\url{https://arxiv.org/abs/math/0309155}.
\bibitem{FP} F. F. Favale and G. P. Pirola, Infinitesimal variation
functions for families of smooth varieties, \emph{Milan J. Math.}
90 (2022), 209--228. \url{https://arxiv.org/abs/2108.02157}.
\bibitem{Fulton} W. Fulton, \emph{Intersection theory}, 2nd ed.,
Springer, 1998. \url{https://doi.org/10.1007/978-1-4612-1700-8}.
\bibitem{Goodwillie} T. G. Goodwillie, Relative algebraic \(K\)-theory
and cyclic homology, \emph{Ann. of Math.} 124 (1986),
347--402. \url{https://doi.org/10.2307/1971283}.
\bibitem{Groth} A. Grothendieck, Montpellier mathematical archive,
cote 14, folios 105--108. \url{https://grothendieck.umontpellier.fr/14.pdf}.
\bibitem{Hartshorne} R. Hartshorne, \emph{Algebraic geometry},
Grad. Texts in Math. 52, Springer, 1977.
\url{https://doi.org/10.1007/978-1-4757-3849-0}.
\bibitem{Illusie} L. Illusie, Frobenius and Hodge degeneration, in
\emph{Introduction to Hodge theory}, SMF/AMS Texts and Monographs
8 (2002), 99--149.
\url{https://www-fourier.univ-grenoble-alpes.fr/~demailly/manuscripts/hodge-ams.pdf}.
\bibitem{Jouanolou} J.-P. Jouanolou, Riemann--Roch sans
d\'enominateurs, \emph{Invent. Math.} 11 (1970), 15--26.
\url{https://doi.org/10.1007/BF01389802}.
\bibitem{Katz} N. M. Katz, Nilpotent connections and the monodromy
theorem: applications of a result of Turrittin, \emph{Publ. Math. IHES}
39 (1970), 175--232. \url{https://doi.org/10.1007/BF02684688}.
\bibitem{KO} N. M. Katz and T. Oda, On the differentiation of de Rham
cohomology classes with respect to parameters, \emph{J. Math. Kyoto
Univ.} 8 (1968), 199--213.
\url{https://doi.org/10.1215/kjm/1250524135}.
\bibitem{KST} M. Kerz, F. Strunk and G. Tamme, Algebraic \(K\)-theory
and descent for blow-ups, \emph{Invent. Math.} 211 (2018),
523--577. \url{https://arxiv.org/abs/1611.08466}.
\bibitem{Kurano} K. Kurano, A remark on the Riemann--Roch formula
on affine schemes associated with Noetherian local rings,
\emph{Tohoku Math. J.} 48 (1996), 121--138.
\url{https://doi.org/10.2748/tmj/1178225414}.
\bibitem{KS} K. Kurano and A. K. Singh, Todd classes of affine cones
of Grassmannians, \emph{Int. Math. Res. Not.} (2002), 1841--1855.
\url{https://doi.org/10.1155/S1073792802204067}.
\bibitem{Loday} J.-L. Loday, \emph{Cyclic homology}, 2nd ed.,
Grundlehren 301, Springer, 1998.
\url{https://doi.org/10.1007/978-3-662-11389-9}.
\bibitem{Matsumura} H. Matsumura, \emph{Commutative ring theory},
Cambridge Stud. Adv. Math. 8, Cambridge University Press, 1986.
\url{https://doi.org/10.1017/CBO9781139171762}.
\bibitem{Stacks} The Stacks Project Authors, \emph{The Stacks Project},
Chow homology and Chern classes. \url{https://stacks.math.columbia.edu/tag/0FEY}.
\bibitem{Stanley} R. P. Stanley, Weyl groups, the hard Lefschetz theorem,
and the Sperner property, \emph{SIAM J. Algebraic Discrete Methods}
1 (1980), 168--184. \url{https://doi.org/10.1137/0601021}.
\bibitem{TT} R. W. Thomason and T. Trobaugh, Higher algebraic \(K\)-theory
of schemes and of derived categories, in \emph{The Grothendieck
Festschrift}, vol.~III, 1990, 247--435.
\url{https://doi.org/10.1007/978-0-8176-4576-2_10}.
\bibitem{Weibel} C. A. Weibel, Mayer--Vietoris sequences and mod \(p\)
\(K\)-theory, \emph{Lecture Notes in Math.} 966 (1982),
390--407. \url{https://doi.org/10.1007/BFb0062185}.
\end{thebibliography}
\end{document}